\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={A Newton polytope criterion for finite-state simulation on the open simplex}}
\title{A Newton polytope criterion for finite-state\\simulation on the open simplex}
\author{Christopher D. Long}
\date{11 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
For a rational function with rational coefficients taking values strictly between zero and one on the open simplex, finite-state simulation from independent letters is equivalent to positivity of two finite lists of face polynomials. The test applies to the reduced homogeneous numerator and its complement. It gives a decision procedure via real quantifier elimination and a quadratic obstruction in three variables.
\end{abstract}

\section{The model and criterion}
Fix $k\ge2$. A deterministic finite automaton reads independent letters of probabilities $x_1,\ldots,x_k$ until it outputs a bit. We require almost sure termination for every $x$ in the open simplex $\Delta$ where each $x_i>0$ and $\sum x_i=1$. No external randomness is supplied. Mossel and Peres \cite{MP} obtained the univariate rationality criterion. Paes Leme and Schneider \cite{PS} disproved the corresponding multivariate sufficiency claim. The issue is that ordinary strict positivity on $\Delta$ leaves some boundary behavior uncontrolled. We use Handelman's positive multiplier theorem \cite{H,DT} to give a finite test on the reduced fraction. The test must control the two possible outputs simultaneously.

We consider rational functions over $\Q$ given by a quotient whose denominator is nowhere zero on $\Delta$. Write the target as $f=P/Q$ for coprime homogeneous polynomials of the same degree over $\Q$, with $0<P<Q$ on $\Delta$. To homogenize a rational expression substitute $x_i/\sum_j x_j$ for each variable, clear denominators and cancel common factors. Set $S=Q-P$. For a nonzero polynomial $H$, let $H_F$ retain exactly the terms whose exponents belong to a nonempty face $F$ of its Newton polytope, the convex hull of its support. Include the whole polytope.

\begin{theorem}
A finite automaton simulates $f$ on $\Delta$ if and only if every $P_F$ and every $S_G$ is strictly positive on $\R_{>0}^k$, with faces taken separately for the two supports.
\end{theorem}

\paragraph{A quadratic obstruction.}
On the three-letter simplex take
\[
 f(x,y,z)=\frac{(x-y)^2+z^2}{2(x+y+z)^2}.
\]
The numerator is positive and bounded above by $(x+y+z)^2$. It has no common factor with the denominator, as substitution of $z=-x-y$ shows. Its face of $z$-degree zero is $(x-y)^2$, which vanishes at $x=y>0$. Thus the target is a quadratic polynomial on the simplex and has no finite-state implementation there.

\newpage\section{The two ingredients}

\begin{lemma}
A nontrivial finite-state output probability is a quotient $A/(A+B)$ with $A,B$ nonzero homogeneous polynomials of the same degree having nonnegative integer coefficients. Each such quotient has a finite-state realization.
\end{lemma}
\begin{proof}
Remove unreachable states and merge terminal states by output. Reset each terminal to the start in one step with transition weight $\sum x_i$. Under an interior law the resulting chain is irreducible. Indeed each reachable state has a path to a terminal by almost sure termination. The expected visits to each terminal per reset cycle equal the respective output probabilities. Mean cycle length is finite since the state space is finite and there is a positive chance of resetting within a bounded number of steps uniformly over starting states for this fixed law. Thus the stationary masses of the two terminals are in the ratio of the output probabilities. The Markov chain tree formula \cite{AF} expresses these masses up to a common factor as sums of directed spanning tree weights rooted at the terminals. Each tree has the same number of edges, each edge weight a sum of letter probabilities. These sums supply $A,B$.

Conversely choose a monomial from the combined lists of $A,B$ with probability proportional to its coefficient, retaining its label. This finite rational choice uses fair bits by rejection from a sufficiently large power of two. Extract each fair bit by comparing an independent pair of letters in a fixed order and repeating on ties. Every loop terminates almost surely for each interior law. Read a fresh word, testing one fixed ordering of the letters of the chosen monomial. On success output the label, otherwise restart. If $Z$ is the sum of all coefficients, the one-round probabilities are $A(x)/Z$ and $B(x)/Z$. Their sum is positive. The finite lists, counters and restarts use finite memory.
\end{proof}

\begin{lemma}[Positive multiplier]
Let $H$ be homogeneous over $\Q$. If every face polynomial is positive on the positive orthant, some homogeneous nonzero $M$ with nonnegative integer coefficients makes $MH$ coefficientwise nonnegative.
\end{lemma}
\begin{proof}
This is the positive multiplier principle of Handelman \cite{H,DT}. We give details to make the coefficient field explicit. Index the support by $a\in E$ and write $H=\sum c_a x^a$. On the closed probability simplex of vectors $(y_a)_{a\in E}$ impose all equations
\[
 y^u=y^v\qquad\left(u,v\in\mathbb Z_{\ge0}^E,\quad
 \sum u_a=\sum v_a,\quad\sum u_a a=\sum v_a a\right).
\]
At a solution, $J=\{a:y_a>0\}$ consists of all support points on a face. Indeed its barycenter lies in the relative interior of the smallest face containing $J$. If another support point on that face were outside $J$, the barycenter could be expressed as a convex combination using that point with positive weight. Rational weights suffice by rational linear feasibility. Clearing denominators would equate a positive monomial to zero. On $J$ the vector $(\log y_a)$ annihilates every integral affine dependence. These span the real kernel by rational elimination, so $\log y_a=b+w\cdot a$ there. Consequently $L(y)=\sum c_a y_a>0$ by face positivity.

The compact subset where $L\le0$ is covered by the open sets where individual binomial equations fail. Choose a finite subcover. Adding a sufficiently large positive integer times the sum of squares of those binomials makes $L$ strictly positive throughout the simplex. Homogenize with $\sum y_a$ and apply P\'olya's positivity theorem \cite{PR} on the closed simplex, multiplying by a further power of $\sum y_a$ to get positive coefficients. Substituting $y_a=x^a$ kills all binomials and yields $H(x)(\sum_{a\in E} x^a)^N$ for some $N\ge0$. This gives the stated multiplier.
\end{proof}

\newpage\section{Proof of the criterion}
The first lemma gives $AS=BP$ on the simplex and hence by homogeneity on the whole orthant. Coprimality gives $A=RP$ and $B=RS$ for a polynomial $R$. For any weight vector the maximal-weight part of a product equals the product of the maximal-weight parts. Every face is exposed by such a vector. The corresponding part of $A$ is nonzero with nonnegative coefficients, so the corresponding part of $P$ has no positive zero. It is nonnegative there by taking the leading term along $x_i\mapsto t^{w_i}x_i$ as $t\to\infty$. This gives strict positivity. Apply the same argument to $B$ and $S$.

Conversely, multiply both $P$ and $S$ by the product of their two multipliers from the second lemma, and clear denominators by a common positive integer. The resulting polynomials meet the first lemma's hypotheses, and their ratio in that lemma is $f$.

There are finitely many faces. Real quantifier elimination decides each positivity test with rational input. After affirmative tests one can enumerate the powers in the multiplier proof until the coefficient conditions hold. This supplies a construction without a useful bound on state count. Neither termination at boundary laws nor a multivariate pushdown characterization follows.

\paragraph{Disclosure.} OpenAI ChatGPT and Codex assisted with the mathematical development, writing and review. The text is primarily AI-generated. The author has checked and understood the statements and results. Independent review of the proofs is pending.

\end{document}